\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{mathrsfs}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hypertexnames=false,pdftitle={Short Cycles in Logarithmic Windows of Endpoint-Regular Luce Permutations},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newtheorem{definition}[theorem]{Definition}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Ee}{\mathbb E}

\newcommand{\one}{\mathbf 1}

\newcommand{\Exp}{\operatorname{Exp}}

\newcommand{\Var}{\operatorname{Var}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dd}{\,d}

\title{Short Cycles in Logarithmic Windows of Endpoint-Regular Luce Permutations}
\author{Christopher D. Long}
\date{1 December 2026}
\newcommand{\luceinput}[1]{#1 of~\cite{EndpointLong}}
\begin{document}
\maketitle
\begin{abstract}
We identify the logarithmic growth coefficient of every fixed cycle length for uniformly endpoint-regularly varying Luce arrays. The joint factorial-moment asymptotics hold on any moving terminal-coordinate interval whose logarithmic length diverges, with a coefficient given by a convolution trace. The expected number of fixed-length cycles crossing a specified logarithmic cut remains bounded uniformly in the cut; a gap of width $d$ gives a bound of order $\exp[-c\exp(cd)]$. The proof uses a point-constraint saddle, scheduled deletion and a discrete logarithmic trace.
\end{abstract}
\tableofcontents
\section{Provenance}
The source of the original arguments is the Luce boundary-cycle manuscript
preserved in the repository at archive \texttt{6178a99}. The paper uses
mixed human- and AI-written text. Human understanding covers part of the
contribution. GPT and Claude were used during development, and Codex assisted
with the proof audit and revision.

\section{Relation to current work}
Chatterjee, Diaconis, and Kim \cite[Section~1, p.~140]{CDK2024} ask for
the laws of fixed points and cycles of Luce permutations. The endpoint
results below give asymptotic answers for the stated rate class.
The joint-cycle question is posed in \cite[Section~5.2]{BCD2026}.
Sellke and Wang \cite[Theorems~1.6 and~1.7]{SellkeWang2026} prove
joint Gaussian limits and logarithmic-location laws for short cycles of
sampled power profiles. On the common right-zero class their convolution
coefficients agree with $\alpha_{\gamma,r}$ below (reversing the sign of
all logarithmic increments leaves the return convolution unchanged).
Their Gaussian conclusion is stronger than the leading factorial-moment
asymptotics and laws of large numbers asserted here. This paper treats a
different class of globally monotone, uniformly endpoint-regular
triangular arrays, allows slowly varying factors, and develops a
scheduled-deletion cycle envelope and discrete logarithmic trace method.
The fixed-order moment asymptotics here must not be used by themselves
to claim a central limit theorem.

\section{Model and endpoint assumptions}\label{sec:endpoint-fixed-universality}

We use terminal rate coordinates.  Put
\[
        \lambda_{n,a}=\theta_{n,n+1-a},
        \qquad 1\le a\le n,
\]
so that terminal coordinate \(a\) is label \(n+1-a\).  Let
\[
        T_{n,a}\sim\Exp(\lambda_{n,a}),
        \qquad
        \tau_n(a)=1+\sum_{b\ne a}\one_{\{T_{n,b}>T_{n,a}\}}
        =n+1-\sigma_n(n+1-a).
\]
Thus $\tau_n$ is conjugate to $\sigma_n$ by the reversal permutation and has
the same cycle counts.  In Gumbel variables
\[
        Y_{n,a}=\log \lambda_{n,a}+G_a,
\]
the fixed-point indicator is
\[
        I_{n,a}=\one\left\{
        \sum_{b\ne a}\one_{\{Y_{n,b}<Y_{n,a}\}}=a-1
        \right\}.
\]
Indeed, label \(n+1-a\) is fixed exactly when there are \(a-1\) labels below
it in priority order.  We write
\[
        F_n=\sum_{a=1}^n I_{n,a}=C_1(\sigma_n)
\]
inside this section.

Multiplying all rates by a common deterministic factor adds the same constant to
all priorities and does not change the Luce order.  The following definition
therefore fixes a convenient normalization.

\begin{definition}[Uniform endpoint regular variation]\label{def:endpoint-rv}
The terminal rate array \((\lambda_{n,a})_{1\le a\le n}\) is
\emph{uniformly endpoint regularly varying with index \(\gamma>0\)} if there
exist positive constants \(s_n\), a constant \(C_0>0\), and a positive
measurable slowly varying function \(L\) at infinity such that the normalized
rates
\[
        \bar\lambda_{n,a}=s_n\lambda_{n,a}
\]
satisfy the following conditions.

\begin{enumerate}[label=(ER\arabic*)]
\item For every sequence \(A_n\to\infty\) with \(A_n=o(n)\),
\[
        \sup_{1\le a\le A_n}
        \left|
        \frac{\bar\lambda_{n,a}}
        {C_0(a/n)^\gamma L(n/a)}-1
        \right|\longrightarrow0.
\]
\item For every \(\delta>0\), there are constants
\(0<c_\delta<C_\delta<\infty\) such that
\[
        c_\delta\le \bar\lambda_{n,a}\le C_\delta,
        \qquad \delta n\le a\le n,
\]
for all sufficiently large \(n\).
\item The normalized terminal rates are nondecreasing:
\[
        \bar\lambda_{n,1}\le\bar\lambda_{n,2}
        \le\cdots\le\bar\lambda_{n,n}.
\]
\end{enumerate}
\end{definition}

A common multiplication of all rates does not change the Luce order.  We
therefore replace \(\lambda_{n,a}\) by \(\bar\lambda_{n,a}\) throughout this
section and suppress the bar.  We use repeatedly the uniform convergence
theorem and Potter bounds for slowly varying functions in the forms of
Bingham, Goldie, and Teugels \cite[Theorems~1.2.1 and~1.5.6]{BGT1987}.

For example, suppose \(\lambda_{n,a}=f(1-a/n)\), where
\[
        f(1-u)\sim C_0u^\gamma L(1/u),\qquad u\downarrow0,
\]
where \(f\) is bounded above and below away from zero on every compact
subinterval of \([0,1)\), and where the function
\(u\mapsto f(1-u)\) is nondecreasing on \((0,1]\).  Then the sampled array
satisfies Definition \ref{def:endpoint-rv}.  The global monotonicity in this
example is intentional: eventual endpoint monotonicity alone would not imply
condition \textup{(ER3)} for the full triangular array.

Set
\[
        A_\gamma=\Gamma(1+1/\gamma),
        \qquad
        K_\gamma=A_\gamma^\gamma,
        \qquad
        c_\gamma=\gamma K_\gamma e^{-K_\gamma}.
\]

The log-displacement density and multiplicative kernel are
\[
 k_\gamma(v)=\gamma K_\gamma e^{-\gamma v}
              \exp(-K_\gamma e^{-\gamma v}),\qquad
 \mathcal K_\gamma(x,y)=y^{-1} k_\gamma(\log(y/x)).
\]
Here $C_r$ denotes the number of cycles of length $r$ and $(x)_j$
the falling factorial, with $(x)_0=1$. The local Fourier and covariance
estimates for cumulative categorical sums, the endpoint edge blocks, and
the weighted rate sums used below are proved in
\cite[Sections~4 and~5]{EndpointLong}; the individual proof steps cite
the numbered results in that version. We require the full-row comparison
for the final two results, so we give its short proof here.
\begin{lemma}[Rate comparison on the entire array]\label{lem:full-array-potter}
Assume \textup{(ER1)} and \textup{(ER2)} of Definition~\ref{def:endpoint-rv}.
For each $0<\beta<\gamma$ there are $c,C>0$ such that, for all sufficiently
large $n$ and $1\le a\le b\le n$,
\[
 c(b/a)^{\gamma-\beta}\le\lambda_{n,b}/\lambda_{n,a}
                         \le C(b/a)^{\gamma+\beta}.
\]
\end{lemma}
\begin{proof}
Write $R_{n,a}$ for the ratio in \textup{(ER1)}. There is a fixed
$\delta>0$ such that $1/2\le R_{n,a}\le 2$ for every $a\le\delta n$ and
all large $n$. Otherwise, choosing successively $n_k\ge k^2$ and
$a_k\le n_k/k$ where the bound fails contradicts \textup{(ER1)}:
take $A_{n_k}=\max(a_k,\lfloor\sqrt{n_k}\rfloor)$ and
$A_n=\lfloor\sqrt n\rfloor$ elsewhere. Shrink $\delta$ so that
$1/\delta$ exceeds the threshold in Potter's bound
\cite[Theorem~1.5.6]{BGT1987}. With $d_n=\lfloor\delta n\rfloor$,
that bound gives the two inequalities for $a\le b\le d_n$.
For $d_n\le a\le b\le n$, \textup{(ER2)} bounds both rate ratios and
$b/a\le2/\delta$. A pair straddling $d_n$ is handled by multiplying
the two comparisons at $d_n$.
\end{proof}
% BEGIN ARCHIVED BLOCK: endpoint-short-cycles
\section{Endpoint short cycles}
\label{sec:endpoint-short-cycles}

Recall that the terminal-coordinate permutation $\tau_n$ is conjugate to
$\sigma_n$ by reversal.  In particular,
\[
        C_r(\tau_n)=C_r(\sigma_n),\qquad r\ge1.
\]
The multiplicative kernel in Proposition
\luceinput{5.18} determines the asymptotic number of every
fixed endpoint cycle length.  Unlike the regular positive-profile regime, each
of these expected cycle counts diverges logarithmically.

For $r\ge1$, put
\[
        \alpha_{\gamma,r}=\frac1r k_\gamma^{*r}(0).
\]
Thus $\alpha_{\gamma,1}=c_\gamma$.

\begin{theorem}[Endpoint short-cycle law]
\label{thm:endpoint-short-cycles}
Assume Definition \ref{def:endpoint-rv}.  For every fixed $R\ge1$ and fixed
nonnegative integers $m_1,\ldots,m_R$,
\[
        \Ee\prod_{r=1}^R(C_r(\sigma_n))_{m_r}
        \sim\prod_{r=1}^R
        (\alpha_{\gamma,r}\log n)^{m_r}.
\]
Consequently, for every fixed $r$,
\[
        \Ee C_r(\sigma_n)
        \sim\frac{k_\gamma^{*r}(0)}r\log n,
\]
and, jointly for every fixed $R$,
\[
        \left(
        \frac{C_1}{\alpha_{\gamma,1}\log n},\ldots,
        \frac{C_R}{\alpha_{\gamma,R}\log n}
        \right)\longrightarrow(1,\ldots,1)
\]
in probability and in every fixed $L^p$, $p<\infty$.
\end{theorem}

The proof has three inputs.  First, we prove a source-to-target endpoint entry
estimate by an endpoint-specific anisotropic local central limit theorem,
mixed noncompact localization under one tilted law, and covariance stability
on the saddle scale.  Second, a death-process envelope localizes every fixed
cycle component in logarithmic coordinates, including components crossing the
mesoscopic cutoff.  Third, a logarithmic trace Riemann sum identifies the
coefficient $k_\gamma^{*r}(0)/r$.

\subsection{General endpoint point constraints}

For fixed $\ell\ge1$, $\eta>0$, and $M<\infty$, define
\[
\begin{aligned}
\mathfrak Q_N(\ell,\eta,M)=\bigl\{&(n,p_1,\ldots,p_\ell,
 q_1,\ldots,q_\ell):
 N\le p_j,q_j\le n/N,\\
& p_1,\ldots,p_\ell\text{ distinct},\quad
 q_1<\cdots<q_\ell,\quad
 q_{j+1}/q_j\ge e^\eta,\\
& e^{-M}\le p_j/q_j\le e^M\quad(1\le j\le\ell)
\bigr\}.
\end{aligned}
\tag{10.1}\label{eq:endpoint-point-admissible}
\]
A uniform assertion below means that the corresponding supremum over
$\mathfrak Q_N(\ell,\eta,M)$ tends to zero as $N\to\infty$.
The coordinates $p_j$ are called \emph{source terminal coordinates}, and the
$q_j$ are the target terminal positions.

Let $P=\{p_1,\ldots,p_\ell\}$ and put
\[
        R_{n,j}=\frac{\lambda_{n,p_j}}{\lambda_{n,q_j}},
        \qquad
        z_j=q_j-j.
\]
For $h=(h_1,\ldots,h_\ell)\in\mathbb R^\ell$, define thresholds
\[
        y_j(h_j)=\log\lambda_{n,q_j}+h_j
\]
and cumulative lower-priority counts
\[
        Z_j(h)=\sum_{b\notin P}
        \one_{\{Y_{n,b}<y_j(h_j)\}},
        \qquad 1\le j\le\ell.
\]
The relevant chamber is
\[
        \mathscr C_{n,q}
        =\{h:y_1(h_1)<\cdots<y_\ell(h_\ell)\}.
\]
Finally, for $R>0$ let
\[
        \varphi_R(h)=R e^{-h}\exp\{-R e^{-h}\}.
\tag{10.2}\label{eq:shifted-gumbel-density}
\]
This is the density of $\log R+G$ when $G$ is standard Gumbel.

\begin{lemma}[Source-to-target endpoint saddle geometry]
\label{lem:endpoint-point-saddle}
Uniformly over $\mathfrak Q_N(\ell,\eta,M)$, the ratios $R_{n,j}$ remain in a
fixed compact subinterval of $(0,\infty)$.  For each $j$, the equation
\[
        M_j(h_j^*)=z_j,
        \qquad
        M_j(h)=\Ee Z_j(h),
\tag{10.3}\label{eq:endpoint-point-saddle-equation}
\]
has a unique solution, and
\[
        h_j^*\longrightarrow g_\gamma:=-\log K_\gamma,
        \qquad
        d_{n,j}:=M_j'(h_j^*)\sim\frac{q_j}{\gamma}.
\tag{10.4}\label{eq:endpoint-point-saddle-asymptotics}
\]
For every fixed $L<\infty$,
\[
        \sup_{|h|\le L}|M_j''(h)|\le C_Lq_j,
        \qquad
        c_Lq_j\le M_j'(h)\le C_Lq_j
\tag{10.5}\label{eq:endpoint-point-mean-derivatives}
\]
whenever $|h-h_j^*|\le1$.  Moreover, there are
$\delta_{\eta,M}>0$, $c_{\eta,M}>0$, and $N_0$ such that, for $N\ge N_0$,
\[
        y_{j+1}(h_{j+1})-y_j(h_j)\ge c_{\eta,M}
\tag{10.6}\label{eq:endpoint-point-chamber-margin}
\]
whenever $|h_j-h_j^*|\le\delta_{\eta,M}$ for every $j$.  Thus this product
neighborhood is contained in $\mathscr C_{n,q}$.
\end{lemma}

\begin{proof}
Uniform regular variation on the fixed multiplicative range
$e^{-M}\le p_j/q_j\le e^M$ gives
\[
        R_{n,j}
        =\left(\frac{p_j}{q_j}\right)^\gamma(1+o(1))
\tag{10.7}\label{eq:endpoint-point-rate-ratio}
\]
uniformly, proving the compactness assertion.  By Lemma
\luceinput{5.3}, including its finite-deletion clause, uniformly on
compact $h$-sets,
\[
        M_j(h)=q_jA_\gamma e^{h/\gamma}(1+o(1)),
\tag{10.8}\label{eq:endpoint-point-mean-asymptotic}
\]
\[
        M_j'(h)=\frac{q_jA_\gamma}{\gamma}
        e^{h/\gamma}(1+o(1)).
\tag{10.9}\label{eq:endpoint-point-mean-prime}
\]
The function $M_j$ is continuous and strictly increasing from $0$ to
$n-\ell$, so the saddle exists uniquely.  Since $z_j/q_j\to1$,
\eqref{eq:endpoint-point-mean-asymptotic} gives
$A_\gamma e^{h_j^*/\gamma}\to1$, equivalently
$h_j^*\to-\log K_\gamma$.  Substitution into
\eqref{eq:endpoint-point-mean-prime} gives
$d_{n,j}\sim q_j/\gamma$.

Termwise differentiation expresses $M_j''$ as a linear combination of the
weighted sums in Lemma \luceinput{5.3} with powers one and two.
This gives \eqref{eq:endpoint-point-mean-derivatives}.

Finally, the target separation and the Potter lower bound imply that, for some
$c_\eta>0$ and all large $N$,
\[
        \log\frac{\lambda_{n,q_{j+1}}}{\lambda_{n,q_j}}
        \ge2c_\eta.
\tag{10.10}\label{eq:endpoint-point-rate-gap}
\]
Indeed, on a fixed compact range of $q_{j+1}/q_j$ this follows from the uniform
convergence theorem, while larger ratios are handled by
$\lambda_{n,q_{j+1}}/\lambda_{n,q_j}
 \ge c(q_{j+1}/q_j)^{\gamma/2}$.
Since all $h_j^*$ converge to the same constant, a sufficiently small fixed
$\delta_{\eta,M}$ gives \eqref{eq:endpoint-point-chamber-margin}.
\end{proof}

\begin{lemma}[Source-to-target endpoint anisotropic local CLT]
\label{lem:endpoint-point-llt}
Let
\[
        D_q=\diag(q_1,\ldots,q_\ell),
        \qquad
        \Sigma(h)=\Var Z(h),
\]
and let $\mathcal U_n$ be the saddle neighborhood in Lemma
\ref{lem:endpoint-point-saddle}.  Uniformly over
$\mathfrak Q_N(\ell,\eta,M)$ and $h\in\mathcal U_n$,
\[
        cD_q\le\Sigma(h)\le CD_q
\tag{10.11}\label{eq:endpoint-point-covariance-comparison}
\]
in quadratic-form order.  For every fixed $A<\infty$, uniformly for lattice
points $v\in\mathbb Z^\ell$ satisfying
\[
        \|D_q^{-1/2}(v-M(h))\|\le A,
\]
we have
\[
\begin{aligned}
\Pp(Z(h)=v)
&=(2\pi)^{-\ell/2}(\det\Sigma(h))^{-1/2}\\
&\quad\times
\exp\left[-\frac12(v-M(h))^T\Sigma(h)^{-1}(v-M(h))\right]
+o\left(\prod_{j=1}^\ell q_j^{-1/2}\right).
\end{aligned}
\tag{10.12}\label{eq:endpoint-point-llt}
\]
For every fixed $\nu<1/6$, there are $C,c>0$ such that
\[
\Pp(Z(h)=v)
\le C\prod_{j=1}^\ell q_j^{-1/2}
\exp\left[-c\sum_{j=1}^\ell
\frac{(v_j-M_j(h_j))^2}{q_j}\right]
\tag{10.13}\label{eq:endpoint-point-local-upper}
\]
whenever
$|v_j-M_j(h_j)|\le q_j^{1/2+\nu}$ for every $j$.
\end{lemma}

\begin{proof}
For $b\notin P$, the vector
\[
        V_b(h)=
        (\one_{\{Y_{n,b}<y_1(h_1)\}},\ldots,
         \one_{\{Y_{n,b}<y_\ell(h_\ell)\}})
\]
has the cumulative categorical support
\[
        (1,\ldots,1),(0,1,\ldots,1),\ldots,
        (0,\ldots,0,1),0.
\]
By \eqref{eq:endpoint-point-chamber-margin}, the adjacent threshold gaps are
uniformly positive in $\mathcal U_n$.  Choose a small multiplicative interval
$[(1-\delta)q_j,(1+\delta)q_j]$ for each $j$, with $\delta$ so small that the
$\ell$ intervals are disjoint.  Uniform regular variation and
\eqref{eq:endpoint-point-saddle-asymptotics} imply that, for every index $b$ in
the $j$-th block, the two categories immediately below and above the threshold
$y_j(h_j)$ both have probability bounded below by a positive constant.
Removing the fixed set $P$ changes each block size by at most $\ell$.
Consequently, for every $j$, there are at least $cq_j$ independent summands
having two atoms whose difference is the coordinate vector $e_j$, with both
atom probabilities at least $c$.  These bounds persist under every bounded
exponential tilt.

The disjoint blocks give the covariance lower bound in
\eqref{eq:endpoint-point-covariance-comparison}.  The upper bound follows from
\[
        \Var Z_j(h)=O(q_j),
\]
which is Lemma \luceinput{5.3} applied at the relevant compact
values of $e^{-h_j}$, followed by Cauchy's inequality.  The same blocks and
Lemma \luceinput{4.1} give, uniformly under bounded tilts,
\[
\left|\Ee e^{iu\cdot(Z(h)-M(h))}\right|
\le\exp\left[-c\sum_{j=1}^\ell
q_j\operatorname{dist}(u_j,2\pi\mathbb Z)^2\right].
\tag{10.14}\label{eq:endpoint-point-fourier}
\]
On the anisotropic box $|u_j|\le A q_j^{-1/2}$, bounded categorical
increments and the covariance upper bound give
\[
\log\Ee e^{iu\cdot(Z-M)}
=-\frac12u^T\Sigma(h)u
+O\left((\max_j|u_j|)\sum_jq_ju_j^2\right).
\]
After the change of variables $u=D_q^{-1/2}w$, the remainder is
$O_A(q_1^{-1/2})=o(1)$.  Fourier inversion and
\eqref{eq:endpoint-point-fourier} control the complementary region on the
product scale.  This proves \eqref{eq:endpoint-point-llt}.  The tilted local
upper bound \eqref{eq:endpoint-point-local-upper} follows from Lemma
\luceinput{4.11}: the tilted covariance upper bound follows
from bounded distortion of the categorical probabilities, and the edge blocks
supply the required tilted concentration estimate.
\end{proof}

\begin{lemma}[Source-to-target mixed localization]
\label{lem:endpoint-point-localization}
There is $L_0=L_0(\ell,\eta,M,\gamma)$ such that the following holds for
$L\ge L_0$.  For $h\in\mathscr C_{n,q}$, set
\[
\begin{aligned}
        B_R(h)&=\{j:h_j>L\},\\
        B_L(h)&=\{j:h_j<-L\},\\
        G(h)&=\{1,\ldots,\ell\}\setminus(B_R(h)\cup B_L(h)),
\end{aligned}
\]
and put
\[
        H_j=z_j-M_j(h_j),\qquad H_0=0.
\]
On every region on which these three sets are fixed,
\[
\begin{aligned}
\Pp(Z(h)=z)
&\le C_L\prod_{j=1}^\ell q_j^{-1/2}
\exp\left[-c\sum_{j\in B_R}|H_j|
           -c\sum_{j\in B_L}q_j\right]\\
&\quad\times
\exp\left[-c_L\sum_{j\in G}
\min\left\{\frac{H_j^2}{q_j},q_j\right\}\right].
\end{aligned}
\tag{10.15}\label{eq:endpoint-point-mixed-bound}
\]
Consequently,
\[
\begin{aligned}
\Pp(Z(h)=z)
&\le C_L\prod_{j=1}^\ell q_j^{-1/2}
\exp\left[-ce^{L/(2\gamma)}\sum_{j\in B_R}q_j
           -c\sum_{j\in B_L}q_j\right]\\
&\quad\times
\exp\left[-c_L\sum_{j\in G}
q_j\min\{(h_j-h_j^*)^2,1\}\right].
\end{aligned}
\tag{10.16}\label{eq:endpoint-point-scaled-bound}
\]
Moreover,
\[
\lim_{L\to\infty}\limsup_{N\to\infty}
\sup_{\mathfrak Q_N(\ell,\eta,M)}
\frac{
\displaystyle
\int_{\mathscr C_{n,q}\cap\{h\notin[-L,L]^\ell\}}
\prod_{j=1}^\ell\varphi_{R_{n,j}}(h_j)
\Pp(Z(h)=z)\dd h
}{\prod_{j=1}^\ell q_j^{-1}}=0.
\tag{10.17}\label{eq:endpoint-point-noncompact}
\]
On every fixed compact cube containing the saddle vectors,
\[
\Pp(Z(h)=z)
\le C\prod_{j=1}^\ell q_j^{-1/2}
\exp\left[-c\sum_{j=1}^\ell
q_j\min\{(h_j-h_j^*)^2,1\}\right].
\tag{10.18}\label{eq:endpoint-point-compact-localization}
\]
\end{lemma}

\begin{proof}
Define interval counts
\[
        W_1=Z_1,\qquad W_j=Z_j-Z_{j-1}\quad(2\le j\le\ell),
\]
with targets
\[
        w_1=q_1-1,\qquad
        w_j=q_j-q_{j-1}-1\quad(2\le j\le\ell).
\]
The target separation gives $c_\eta q_j\le w_j\le q_j$.  Let
$m_j=\Ee W_j$ and $d_j=w_j-m_j$; then $d_j=H_j-H_{j-1}$.
For $j\in G$, one has $m_j\le M_j(h_j)=O_L(q_j)$, and hence
$|d_j|=O_L(q_j)$.

Fix the offender sets.  Let
\[
        K_h(\theta)=\log\Ee
        \exp\{\theta\cdot(W(h)-m(h))\}
\]
be the centered interval-coordinate cumulant, and let
\[
        (\mathcal T\alpha)_k=\sum_{j\ge k}\alpha_j.
\]
Then
$(\mathcal T\alpha)\cdot d=\alpha\cdot H$.
Choose $\delta>0$ sufficiently small and set
\[
        \alpha_j^-=-\delta\one_{\{j\in B_R\}},
        \qquad
        \alpha_j^+=\delta\one_{\{j\in B_L\}}.
\]
On $G$, use the local interval tilt
\[
        \lambda_j=
        \begin{cases}
        \delta_Ld_j/q_j,& |d_j|\le\varepsilon q_j,\\
        \delta_L\operatorname{sgn}(d_j),& |d_j|>\varepsilon q_j,
        \end{cases}
\]
where $\varepsilon<c_\eta/4$ and $\delta_L>0$ is sufficiently small; put
$\lambda_j=0$ off $G$.  Use the single total interval-coordinate tilt
\[
        \Theta=\mathcal T\alpha^-+\mathcal T\alpha^++\lambda.
\tag{10.19}\label{eq:endpoint-point-total-tilt}
\]
Generalized H\"older inequality yields
\[
\begin{aligned}
K_h(\Theta)
&\le\frac13K_h(3\mathcal T\alpha^-)
 +\frac13K_h(3\mathcal T\alpha^+)
 +\frac13K_h(3\lambda).
\end{aligned}
\tag{10.20}\label{eq:endpoint-point-holder}
\]

By \eqref{eq:endpoint-point-mean-asymptotic}, for large $L$,
\[
\begin{array}{lll}
 j\in B_R:&M_j(h_j)\ge ce^{L/\gamma}q_j,&H_j<0,\\[1mm]
 j\in B_L:&M_j(h_j)\le Ce^{-L/\gamma}q_j,&0<H_j\le q_j.
\end{array}
\tag{10.21}\label{eq:endpoint-point-offender-geometry}
\]
The proof of Lemma
\luceinput{4.9} applies to the present nested
lower-priority counts without change.  Applied with parameter $3\delta$, it
gives
\[
        -3\alpha^-\cdot H+K_h(3\mathcal T\alpha^-)
        \le-c\sum_{j\in B_R}|H_j|,
\tag{10.22}\label{eq:endpoint-point-right-cost}
\]
\[
        -3\alpha^+\cdot H+K_h(3\mathcal T\alpha^+)
        \le-c\sum_{j\in B_L}q_j.
\tag{10.23}\label{eq:endpoint-point-left-cost}
\]
Under every bounded interval tilt, the weighted-sum estimate gives
\[
        \Var_\xi(v\cdot W(h))\le C_L\sum_{j\in G}q_jv_j^2
\]
for $v$ supported on $G$.  Taylor's formula for the cumulant and the choice of
$\delta_L$ therefore give
\[
        -3\lambda\cdot d+K_h(3\lambda)
        \le-c_L\sum_{j\in G}
        \min\left\{\frac{d_j^2}{q_j},q_j\right\}.
\tag{10.24}\label{eq:endpoint-point-local-cost}
\]

All coordinates of $\Theta$ are bounded for fixed $L$.  For every locally
regular coordinate $j\in G$ with $|d_j|\le\varepsilon q_j$, the interval mean
is at least $(c_\eta/2)q_j$.  The middle-block argument in Lemma
\luceinput{5.6}, with $q_j$ in place of $a_j$ and with
the fixed deletion set $P$, supplies forward two-atom blocks of order $q_j$.
They can be chosen disjointly, and persist under the total tilt.  After
projection onto the locally regular coordinates, Lemma
\luceinput{4.6} gives
\[
        \Pp_\Theta(W_{G_0}=w_{G_0})
        \le C_L\prod_{j\in G_0}q_j^{-1/2}.
\tag{10.25}\label{eq:endpoint-point-tilted-factor}
\]
The exact change-of-measure identity, together with
\eqref{eq:endpoint-point-holder}--\eqref{eq:endpoint-point-tilted-factor},
gives the desired exponential estimate first in terms of the interval
residuals $d_j$.  Indices lacking a local factor carry a fixed exponential
loss of order $q_j$, which absorbs the missing factor $q_j^{-1/2}$.

To pass from interval to cumulative residuals without losing boundary terms,
apply Lemma \luceinput{4.4} with $A_j=q_j$, with its
$B_-$ equal to the present $B_R$, and its $B_+$ equal to the present $B_L$.
The assumptions follow from $|d_j|=O_L(q_j)$ on $G$ and
$|H_j|\le q_j$ on $B_L$.  Reserving a fixed fraction of the offender costs
proves \eqref{eq:endpoint-point-mixed-bound}.  On $G$, the derivative bounds
and monotonicity imply
\[
        |H_j|\ge c_Lq_j\min\{|h_j-h_j^*|,1\}.
\]
On $B_R$, \eqref{eq:endpoint-point-offender-geometry} gives
$|H_j|\ge ce^{L/\gamma}q_j$.  This proves
\eqref{eq:endpoint-point-scaled-bound}; the compact estimate
\eqref{eq:endpoint-point-compact-localization} is the case with no offenders.

It remains to integrate the tail.  By
\eqref{eq:endpoint-point-rate-ratio}, $R_{n,j}$ lies in a fixed compact
subinterval of $(0,\infty)$.  Uniformly in such $R$,
\[
        \varphi_R(h)\le Ce^{-h}\quad(h\ge0),
        \qquad
        \varphi_R(h)\le Ce^{-h}e^{-ce^{-h}}\quad(h\le0).
\tag{10.26}\label{eq:endpoint-point-density-tails}
\]
Each nonoffending coordinate contributes $O(q_j^{-1/2})$ after integration on
its Gaussian scale, in addition to the prefactor $q_j^{-1/2}$.  For every
offender, the exponential loss in \eqref{eq:endpoint-point-scaled-bound}
absorbs the missing local factor, and the remaining density tail tends to zero
as $L\to\infty$.  Summing over the finitely many offender sets proves
\eqref{eq:endpoint-point-noncompact}.
\end{proof}

\begin{lemma}[Source-to-target covariance stability]
\label{lem:endpoint-point-covariance-stability}
Let
\[
        H_q=\diag(q_1^{-1/2},\ldots,q_\ell^{-1/2}),
        \qquad \Sigma_*=\Sigma(h^*).
\]
For every fixed $A<\infty$,
\[
\sup_{\|u\|\le A}
\left\|
D_q^{-1/2}
\bigl[\Sigma(h^*+H_qu)-\Sigma_*\bigr]
D_q^{-1/2}
\right\|_{\mathrm{op}}\longrightarrow0
\tag{10.27}\label{eq:endpoint-point-covariance-stability}
\]
uniformly over $\mathfrak Q_N(\ell,\eta,M)$.  Consequently,
\[
        \frac{\det\Sigma(h^*+H_qu)}{\det\Sigma_*}\longrightarrow1
\tag{10.28}\label{eq:endpoint-point-determinant-stability}
\]
and
\[
\left\|
D_q^{1/2}
\bigl[\Sigma(h^*+H_qu)^{-1}-\Sigma_*^{-1}\bigr]
D_q^{1/2}
\right\|_{\mathrm{op}}\longrightarrow0
\tag{10.29}\label{eq:endpoint-point-inverse-stability}
\]
uniformly on the same sets.
\end{lemma}

\begin{proof}
For $j\le k$, put
\[
        p_{b,j}(h_j)=
        \exp\left(-e^{-h_j}
        \frac{\lambda_{n,b}}{\lambda_{n,q_j}}\right).
\]
The threshold events are nested in the chamber, so
\[
        \Sigma_{jk}(h)
        =\sum_{b\notin P}p_{b,j}(h_j)(1-p_{b,k}(h_k)).
\tag{10.30}\label{eq:endpoint-point-covariance-entry}
\]
Lemma \luceinput{5.3}, with power one, gives on a fixed saddle
neighborhood
\[
        |\partial_{h_j}\Sigma_{jk}(h)|\le Cq_j,
        \qquad
        |\partial_{h_k}\Sigma_{jk}(h)|\le Cq_k.
\]
Hence, for $\|u\|\le A$,
\[
        |\Sigma_{jk}(h^*+H_qu)-\Sigma_{jk}(h^*)|
        \le C_A(\sqrt{q_j}+\sqrt{q_k}).
\]
After division by $\sqrt{q_jq_k}$ this is at most
$C_A(q_j^{-1/2}+q_k^{-1/2})\le2C_Aq_1^{-1/2}$.  Since $\ell$ is fixed,
\eqref{eq:endpoint-point-covariance-stability} follows.  The normalized
covariance matrices remain in a compact subset of the positive-definite
matrices by \eqref{eq:endpoint-point-covariance-comparison}; continuity of
determinant and inversion gives
\eqref{eq:endpoint-point-determinant-stability}--
\eqref{eq:endpoint-point-inverse-stability}.
\end{proof}

\begin{lemma}[Endpoint integrated point-constraint saddle]
\label{lem:endpoint-general-integrated-saddle}
Uniformly over $\mathfrak Q_N(\ell,\eta,M)$,
\[
\begin{aligned}
&\int_{\mathscr C_{n,q}}
\prod_{j=1}^\ell\varphi_{R_{n,j}}(h_j)
\Pp(Z(h)=z)\dd h\\
&\qquad=(1+o(1))
\prod_{j=1}^\ell
\frac{\varphi_{R_{n,j}}(h_j^*)}{d_{n,j}},
\end{aligned}
\tag{10.31}\label{eq:endpoint-point-integrated-saddle}
\]
where $d_{n,j}=M_j'(h_j^*)$.
\end{lemma}

\begin{proof}
By Lemma \ref{lem:endpoint-point-localization}, it suffices first to integrate
over a fixed compact cube and then over a shrinking saddle neighborhood; the
complement is $o(\prod_jq_j^{-1})$.  Put
\[
        h=h^*+H_qu,
        \qquad
        D_n=\diag(d_{n,1},\ldots,d_{n,\ell}).
\]
For bounded $u$, Taylor's theorem and
\eqref{eq:endpoint-point-mean-derivatives} give
\[
        M(h)-z=D_nH_qu+o(D_q^{1/2})
\tag{10.32}\label{eq:endpoint-point-mean-taylor}
\]
uniformly.  The density factors satisfy
\[
        \prod_j\varphi_{R_{n,j}}(h_j)
        =\prod_j\varphi_{R_{n,j}}(h_j^*)(1+o(1))
\]
on bounded $u$-balls.  Lemma \ref{lem:endpoint-point-llt} and Lemma
\ref{lem:endpoint-point-covariance-stability} therefore give, uniformly on
such balls, the Gaussian integrand with covariance $\Sigma_*$ and mean shift
$D_nH_qu$.

Since $\dd h=|\det H_q|\dd u$, the Gaussian integral contributes
\[
\begin{aligned}
&(2\pi)^{-\ell/2}(\det\Sigma_*)^{-1/2}|\det H_q|\\
&\quad\times
\int_{\mathbb R^\ell}
\exp\left[-\frac12u^TH_q^TD_n^T
\Sigma_*^{-1}D_nH_qu\right]\dd u
=|\det D_n|^{-1}.
\end{aligned}
\tag{10.33}\label{eq:endpoint-point-determinant-cancellation}
\]
Indeed,
\[
\det(H_q^TD_n^T\Sigma_*^{-1}D_nH_q)
=|\det H_q|^2|\det D_n|^2(\det\Sigma_*)^{-1}.
\]
The compact localization bound
\eqref{eq:endpoint-point-compact-localization} is an integrable Gaussian
majorant in $u$, and
\eqref{eq:endpoint-point-noncompact} handles the outer region.  Dominated
convergence proves \eqref{eq:endpoint-point-integrated-saddle}.
\end{proof}

\begin{proposition}[Separated endpoint entry estimate]
\label{prop:endpoint-general-entry}
Uniformly over $\mathfrak Q_N(\ell,\eta,M)$,
\[
        \Pp(\tau_n(p_j)=q_j,\ 1\le j\le\ell)
        =(1+o(1))\prod_{j=1}^\ell
        \frac1{q_j}k_\gamma\!\left(\log\frac{q_j}{p_j}\right).
\tag{10.34}\label{eq:endpoint-general-entry}
\]
\end{proposition}

\begin{proof}
Condition on the specified centered Gumbels $G_{p_j}$ and put
\[
        h_j=\log R_{n,j}+G_{p_j}.
\]
Then the specified priority is
$Y_{n,p_j}=\log\lambda_{n,q_j}+h_j$, and $h_j$ has density
$\varphi_{R_{n,j}}$.  Since $q_1<\cdots<q_\ell$, the point constraints force
$Y_{n,p_1}<\cdots<Y_{n,p_\ell}$.  In this chamber exactly $j-1$ specified
priorities lie below the $j$-th threshold, so the event is equivalent to
$Z_j(h)=q_j-j$ for all $j$.  Thus the probability is exactly the integral in
\eqref{eq:endpoint-point-integrated-saddle}.

By Lemma \ref{lem:endpoint-point-saddle},
$h_j^*\to-\log K_\gamma$ and $d_{n,j}\sim q_j/\gamma$.  Therefore
\[
\begin{aligned}
\frac{\varphi_{R_{n,j}}(h_j^*)}{d_{n,j}}
&=\frac{\gamma K_\gamma}{q_j}
R_{n,j}e^{-K_\gamma R_{n,j}}(1+o(1))\\
&=\frac1{q_j}k_\gamma\!\left(\log\frac{q_j}{p_j}\right)(1+o(1)),
\end{aligned}
\]
where the second equality uses
\eqref{eq:endpoint-point-rate-ratio}.  Multiply over $j$.
\end{proof}

\subsection{A global cycle envelope}

The next lemma makes precise the monotonicity used when forced deletions are
interspersed with ordinary Luce deletions.

\begin{lemma}[Scheduled-deletion survival]
\label{lem:scheduled-deletion-survival}
Let $S$ be a finite set of labels with positive rates, and let $p\in S$.  Start
from $S$ and run a schedule in which each step is either an ordinary Luce
deletion from the current set or a forced removal of a chosen competitor
$c\ne p$.  The forced choices may depend on the previously exposed history.
For $m\ge0$, the probability that $p$ is still present after $m$ ordinary
deletions is at most
\[
        H_m(S,p):=
        \Pp\left(\#\{b\in S\setminus\{p\}:T_b<T_p\}\ge m\right)
\tag{10.35}\label{eq:scheduled-survival-function}
\]
for an unmodified exponential race on $S$.
\end{lemma}

\begin{proof}
The function $H_m(S,p)$ is increasing under addition of competitors, by
coupling the clocks.  It also satisfies the exact recursion
\[
        H_m(S,p)=
        \sum_{b\in S\setminus\{p\}}
        \frac{\lambda_b}{\sum_{c\in S}\lambda_c}
        H_{m-1}(S\setminus\{b\},p),
        \qquad m\ge1,
\tag{10.36}\label{eq:scheduled-survival-recursion}
\]
with $H_0=1$: to survive $m$ ordinary deletions, the first ordinary deletion
must be a competitor $b$, after which memorylessness leaves the same problem
with $m-1$ deletions.

Induct on the remaining schedule.  If the next step is a forced removal of
$c$, the induction hypothesis and monotonicity give a bound by
$H_m(S\setminus\{c\},p)\le H_m(S,p)$.  If the next step is ordinary, condition
on the deleted label and use \eqref{eq:scheduled-survival-recursion}.  This
also covers adaptive forced choices after conditioning on the current history.
\end{proof}

\begin{lemma}[Forced-deletion bound]
\label{lem:forced-deletion}
Consider compatible point constraints
$\tau_n(p_i)=q_i$, $1\le i\le L$, with distinct sources and distinct targets.
Then
\[
        \Pp(\tau_n(p_i)=q_i,\ 1\le i\le L)
        \le C^L\prod_{i=1}^L
        \frac{\lambda_{n,p_i}}{q_i\lambda_{n,q_i}}.
\tag{10.37}\label{eq:forced-deletion-basic}
\]
If $(p_*,q_*)$ is one distinguished constraint, the right-hand side may be
multiplied by
\[
        \Pp(\tau_n(p_*)\le q_*+L).
\tag{10.38}\label{eq:forced-deletion-survival-factor}
\]
\end{lemma}

\begin{proof}
Expose the increasing exponential race as a pure-death chain.  When $q$ labels
are alive, every alive set has total rate at least
\[
        \sum_{b\le q}\lambda_{n,b}
        \ge c_\Sigma q\lambda_{n,q}
\]
by Lemma \luceinput{5.2}.  Hence the conditional probability of
deleting source $p_i$ at level $q_i$ is at most
$C\lambda_{n,p_i}/(q_i\lambda_{n,q_i})$.  Sum over compatible death histories
and pull out these bounds at the forced levels.  The remaining transition
weights have total mass at most one, proving
\eqref{eq:forced-deletion-basic}.

For the refinement, retain the condition that $p_*$ survives until level
$q_*$.  Before that level at most $L-1$ deletions are forced.  Thus the
residual schedule contains at least $n-q_*-L$ ordinary deletions before
$p_*$ may be removed.  Lemma \ref{lem:scheduled-deletion-survival} bounds the
residual path mass by
\[
\begin{aligned}
H_{n-q_*-L}([n],p_*)
&=\Pp\left(\#\{b\ne p_*:T_b<T_{p_*}\}
\ge n-q_*-L\right)\\
&=\Pp(\tau_n(p_*)\le q_*+L),
\end{aligned}
\]
which proves \eqref{eq:forced-deletion-survival-factor}.
\end{proof}

\begin{lemma}[Endpoint survival tail]
\label{lem:endpoint-survival-tail}
Put
\[
        U_n=\left\lfloor\frac{n}{(\log n)^2}\right\rfloor,
        \qquad V_n=2U_n.
\]
There are constants $C,c,\delta>0$ such that, uniformly for
$1\le q<p\le n$, $q\le U_n$, and every fixed $L$,
\[
        \Pp(\tau_n(p)\le q+L)
        \le C\exp\left\{-c
        \left(\frac{p\wedge V_n}{q+L}\right)^\delta\right\}.
\tag{10.39}\label{eq:endpoint-survival-tail}
\]
\end{lemma}

\begin{proof}
Put $m=q+L$, $\widetilde p=p\wedge V_n$, and choose
$\beta\in(0,\gamma)$ and $\delta=\beta/(1+\beta)$.  If
$d=\widetilde p/m$ is bounded, enlarge $C$.  Otherwise let
$s=\lfloor m d^\delta\rfloor$.  Then $Cm\le s\le\widetilde p/2$, so in
particular the block $\{1,\ldots,s\}$ does not contain $p$.  Take
$t=1/\lambda_{n,s}$.  For every $b\le s$,
\[
        \Pp(T_{n,b}>t)=e^{-\lambda_{n,b}/\lambda_{n,s}}\ge e^{-1}.
\]
If $T_{n,p}<t$ and at least $m$ of these first $s$ clocks exceed $t$, then at
least $m$ clocks exceed $T_{n,p}$, so $\tau_n(p)\ge m+1$.  Therefore
\[
        \Pp(\tau_n(p)\le m)
        \le e^{-\lambda_{n,p}/\lambda_{n,s}}+e^{-cs}
\]
by a binomial Chernoff bound.  Potter's lower bound and monotonicity give
\[
        \lambda_{n,p}/\lambda_{n,s}
        \ge c(\widetilde p/s)^\beta.
\]
By the choice of $s$, both $s$ and $(\widetilde p/s)^\beta$ are bounded below
by a constant times $d^\delta$.  This proves
\eqref{eq:endpoint-survival-tail}.
\end{proof}

Let $\Gamma$ be a prescribed collection of pairwise vertex-disjoint directed
cycles in terminal coordinates, and let $E_\Gamma$ be the event that all those
cycles occur.  For a cycle component $\gamma$ define its capped logarithmic
oscillation by
\[
        \omega_{U_n}(\gamma)
        =\operatorname{osc}_{a\in\gamma}\log(a\wedge U_n).
\tag{10.40}\label{eq:capped-log-oscillation}
\]

\begin{lemma}[Capped path drop]
\label{lem:capped-path-drop}
Let $\gamma$ be a nontrivial directed cycle containing at least one vertex not
exceeding $U_n$.  There is a downward edge $p\mapsto q$ of $\gamma$ such that
$q\le U_n$ and
\[
        \frac{p\wedge V_n}{q}
        \ge\exp\{\omega_{U_n}(\gamma)/|\gamma|\}.
\tag{10.41}\label{eq:capped-path-drop}
\]
\end{lemma}

\begin{proof}
If $\omega_{U_n}(\gamma)=0$, then the component must contain a vertex above
$U_n$ and a vertex equal to $U_n$; any directed entrance from the upper part
to a vertex not exceeding $U_n$ gives a downward edge satisfying
\eqref{eq:capped-path-drop}.  Assume henceforth that the oscillation is
positive.  Choose vertices whose capped logarithms attain the maximum and
minimum, and follow the directed cycle from the former to the latter.  Put
$z_i=v_i\wedge U_n$ along this path.  The product of the ratios
$z_i/z_{i+1}$ over the downward capped steps is at least the net ratio between
the endpoints, namely $e^{\omega_{U_n}(\gamma)}$.  There are at most
$|\gamma|$ steps, so one downward capped step has ratio at least the right-hand
side of \eqref{eq:capped-path-drop}.  For that step,
$z_{i+1}=q\le U_n$ and
$p\wedge V_n\ge p\wedge U_n=z_i$, which proves the claim.
\end{proof}

\begin{corollary}[Cycle envelope]
\label{cor:endpoint-cycle-envelope}
If $L$ is the total number of vertices of $\Gamma$, then
\[
        \Pp(E_\Gamma)
        \le\frac{C_L}{\prod_{a\in V(\Gamma)}a}.
\tag{10.42}\label{eq:cycle-envelope-basic}
\]
If $\gamma$ is a nontrivial component meeting $[1,U_n]$, then
\[
        \Pp(E_\Gamma)
        \le\frac{C_L}{\prod_{a\in V(\Gamma)}a}
        \Psi_L(\omega_{U_n}(\gamma)),
\tag{10.43}\label{eq:cycle-envelope-component}
\]
where
\[
        \Psi_L(x)=C_L\exp\{-c_Le^{c_Lx}\}.
\tag{10.44}\label{eq:cycle-envelope-psi}
\]
Consequently, if
\[
        \Omega_{U_n}(\Gamma)
        =\max_{\substack{\gamma\text{ nontrivial}\
                         \gamma\cap[1,U_n]\ne\varnothing}}
        \omega_{U_n}(\gamma),
\]
then, whenever the maximum is over a nonempty set,
\[
        \Pp(E_\Gamma)
        \le\frac{C_L}{\prod_{a\in V(\Gamma)}a}
        \Psi_L(\Omega_{U_n}(\Gamma)).
\tag{10.45}\label{eq:cycle-envelope-maximum}
\]
\end{corollary}

\begin{proof}
Apply Lemma \ref{lem:forced-deletion}.  Around every directed cycle the rate
ratios telescope:
\[
        \prod_{a\mapsto b}
        \frac{\lambda_{n,a}}{b\lambda_{n,b}}
        =\frac1{\prod_{a\in\gamma}a}.
\]
This proves \eqref{eq:cycle-envelope-basic}.  For a component meeting
$[1,U_n]$, choose the edge supplied by Lemma \ref{lem:capped-path-drop} as the
distinguished constraint in Lemma \ref{lem:forced-deletion}.  Lemma
\ref{lem:endpoint-survival-tail} gives
\eqref{eq:cycle-envelope-component}.  Choosing a component attaining the
maximum gives \eqref{eq:cycle-envelope-maximum}.
\end{proof}

\subsection{The logarithmic trace}

\begin{lemma}[Continuum multiplicative trace]
\label{lem:continuum-endpoint-trace}
For every fixed $r\ge1$,
\[
        I_r(T):=\int_{[0,T]^r}
        \prod_{j=1}^r k_\gamma(x_{j+1}-x_j)
        \dd x_1\cdots\dd x_r
        =T k_\gamma^{*r}(0)+O_r(1),
\tag{10.46}\label{eq:continuum-endpoint-trace}
\]
where $x_{r+1}=x_1$.
\end{lemma}

\begin{proof}
For $r=1$ the identity is exact.  For $r\ge2$, put
$z_j=x_{j+1}-x_j$, $1\le j<r$, and
$z_r=-\sum_{j<r}z_j$.  If $s_0=0$ and
$s_j=z_1+\cdots+z_j$, let
$\mathcal R(z)=\max_js_j-\min_js_j$.  The admissible translations $x_1$ have
length $[T-\mathcal R(z)]_+$, so
\[
        I_r(T)=\int_{\mathbb R^{r-1}}[T-\mathcal R(z)]_+
        \prod_{j=1}^r k_\gamma(z_j)\dd z_1\cdots\dd z_{r-1}.
\]
The product integral without the bracket is $k_\gamma^{*r}(0)$.  The density
$k_\gamma$ has an exponential right tail, a superexponential left tail, and a
finite first absolute moment.  Since
$\mathcal R(z)\le2\sum_{j<r}|z_j|$, the error integral is finite uniformly in
$T$.
\end{proof}

We shall use the elementary harmonic-coordinate bounds
\[
        \sum_{A\le a\le B}\frac1a
        \le1+\log(B/A),
\tag{10.47}\label{eq:harmonic-interval-bound}
\]
and, for $J_a=[\log a,\log(a+1))$,
\[
        |J_a|=\frac1a+O(a^{-2}).
\tag{10.48}\label{eq:log-cell-length}
\]

\begin{lemma}[Discrete endpoint trace]
\label{lem:discrete-endpoint-trace}
Let $L_n\to\infty$, $U_n=o(n)$, and
$T_n=\log(U_n/L_n)\to\infty$.  Then
\[
\begin{aligned}
&\sum_{\substack{L_n\le a_1,\ldots,a_r\le U_n\\
        a_1,\ldots,a_r\text{ distinct}}}
        \prod_{j=1}^r\frac1{a_{j+1}}
        k_\gamma\!\left(\log\frac{a_{j+1}}{a_j}\right)\\
&\qquad=k_\gamma^{*r}(0)T_n+o(T_n),
\end{aligned}
\tag{10.49}\label{eq:discrete-endpoint-trace}
\]
where $a_{r+1}=a_1$.
\end{lemma}

\begin{proof}
Because $\prod_ja_{j+1}^{-1}=\prod_ja_j^{-1}$, the sum is a logarithmic
Riemann sum.  First restrict to
$\operatorname{osc}(\log a_1,\ldots,\log a_r)\le M$.  On this region the
cyclic kernel product and its first derivatives are bounded by a constant
depending on $r,M$.  Using the cells $J_a$ in
\eqref{eq:log-cell-length}, cell integration and
\eqref{eq:harmonic-interval-bound} show that the difference from the continuum
integral over $[\log L_n,\log U_n]^r$ is
\[
        O_{r,M}(T_n/L_n)=o(T_n).
\tag{10.50}\label{eq:trace-riemann-error}
\]
The same bound controls the replacement of $1/a$ by $|J_a|$.

We next record a uniform discrete tail bound.  The local supremum of
$k_\gamma$ over an interval of length one is bounded by an integrable density
$\overline k_\gamma$ having the same exponential right tail, a
superexponential left tail, and a finite first moment.  Enlarging every
logarithmic cell by one and using
\eqref{eq:harmonic-interval-bound}, the discrete cyclic sum with oscillation
larger than $M$ is bounded by a constant times the corresponding continuum
cyclic integral with $k_\gamma$ replaced by $\overline k_\gamma$ and
oscillation larger than $M-r$.  The increment representation in Lemma
\ref{lem:continuum-endpoint-trace} therefore gives
\[
\lim_{M\to\infty}\sup_n\frac1{T_n}
\sum_{\substack{L_n\le a_1,\ldots,a_r\le U_n\\
 \operatorname{osc}(\log a)>M}}
\prod_{j=1}^r\frac1{a_{j+1}}
 k_\gamma\!\left(\log\frac{a_{j+1}}{a_j}\right)=0.
\tag{10.51}\label{eq:trace-discrete-tail}
\]

Finally, an equality $a_i=a_j$ replaces one harmonic factor by a square:
$\sum_{a\ge L_n}a^{-2}=O(L_n^{-1})$.  The remaining localized relative sums
are uniformly bounded by the same convolution majorant, so all equality
diagonals contribute $O_r(L_n^{-1})$.  Combine
\eqref{eq:trace-riemann-error}--\eqref{eq:trace-discrete-tail} with Lemma
\ref{lem:continuum-endpoint-trace}, and then let $M\to\infty$.
\end{proof}

\subsection{Factorial-moment summation}

The next elementary observation is used repeatedly.  If a component has
$r$ vertices, one may choose one logarithmic translation coordinate and
$r-1$ relative coordinates.  By \eqref{eq:harmonic-interval-bound}, if its
logarithmic oscillation is at most $x$, the total harmonic mass of the relative
coordinates is at most $C_r(1+x)^{r-1}$.  For an ordered collection of $m$
components and $L$ vertices, the corresponding bound is
\[
        C_L(1+x)^{L-m}(1+T_n)^m.
\tag{10.52}\label{eq:component-harmonic-volume}
\]
If one component is required to meet $[1,L_n)$, one of the $T_n$ translation
factors in \eqref{eq:component-harmonic-volume} is replaced by
$O(1+\log L_n+x)$.  If a component crosses $U_n$ and its capped oscillation is
at most $x$, its lower anchor belongs to $[U_ne^{-x},U_n]$, so its translation
factor is $O(1+x)$ rather than $T_n$; each vertex above $U_n$ contributes the
harmonic factor
\[
        H_n:=\sum_{a>U_n}\frac1a=O(\log\log n).
\tag{10.53}\label{eq:upper-harmonic-mass}
\]
These bounds follow by summing the nonanchor vertices successively over
multiplicative intervals and will be used without further comment.

\begin{lemma}[Negligible endpoint cycle configurations]
\label{lem:negligible-endpoint-cycle-configurations}
Fix an ordered collection of $m$ cycle components with total number of vertices
$L$.  Put
\[
        L_n=\lceil\log n\rceil,
        \qquad
        U_n=\left\lfloor\frac{n}{(\log n)^2}\right\rfloor,
        \qquad
        T_n=\log(U_n/L_n).
\]
Then:
\begin{enumerate}[label=(\roman*)]
\item among collections with all vertices in $[L_n,U_n]$, the total probability
of those for which some nontrivial component has logarithmic oscillation greater
than $M$ is at most $\varepsilon_M T_n^m$, where
$\varepsilon_M\downarrow0$;
\item if all component oscillations are at most $M$, the total probability of
collections containing two vertices at logarithmic distance at most $\eta$ is
at most
\[
        C_{L,M}\eta T_n^m+O_{L,M}(T_n^{m-1});
\tag{10.54}\label{eq:close-cycle-configurations}
\]
\item collections having at least one vertex outside $[L_n,U_n]$ contribute
$o(T_n^m)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), let $\Omega$ be the maximum logarithmic oscillation among the
nontrivial components.  Since all vertices are at most $U_n$, this is the same
as $\Omega_{U_n}(\Gamma)$.  Corollary
\ref{cor:endpoint-cycle-envelope} and
\eqref{eq:component-harmonic-volume} give, after decomposing
$\Omega\in[k,k+1)$,
\[
\begin{aligned}
&\sum_{\substack{\Gamma:\ V(\Gamma)\subset[L_n,U_n]\\
                  \Omega(\Gamma)>M}}
\Pp(E_\Gamma)\\
&\qquad\le C_LT_n^m
\sum_{k\ge M}(2+k)^{L-m}\Psi_L(k)
=:\varepsilon_MT_n^m.
\end{aligned}
\]
The superexponential decay in \eqref{eq:cycle-envelope-psi} gives
$\varepsilon_M\downarrow0$.

For (ii), parameterize each component by one translation coordinate and its
bounded relative coordinates.  If the close pair lies in one component, it
cuts out a band of width $O(\eta)$ in a bounded relative-coordinate domain.
The logarithmic lattice error is $O(L_n^{-1})$ by
\eqref{eq:harmonic-interval-bound}.  Summing the remaining coordinates gives
$O_{L,M}((\eta+L_n^{-1})T_n^m)$.  If the close pair lies in two different
components, it links two translation coordinates within a bounded interval
whose length depends only on $M$, and therefore removes one free translation
factor.  Its contribution is $O_{L,M}(T_n^{m-1})$.  This proves
\eqref{eq:close-cycle-configurations}.

For (iii), first consider collections with no vertex above $U_n$ but with a
vertex below $L_n$.  Use the maximum-oscillation envelope as in (i).  By the
observation preceding the lemma, the component meeting the lower range has
translation mass $O(1+\log L_n+\Omega)$ rather than $T_n$.  Hence the total is
bounded by
\[
        C_LT_n^{m-1}
        \sum_{k\ge0}(1+\log L_n+k)(2+k)^{L-m}\Psi_L(k)
        =O_L((1+\log L_n)T_n^{m-1})
        =o(T_n^m).
\tag{10.55}\label{eq:lower-boundary-cycle-sum}
\]
The case in which all components are fixed points follows directly from
$\sum_{a<L_n}a^{-1}=O(\log\log n)$ and the same conclusion.

Now suppose that some vertex exceeds $U_n$.  A component lying wholly above
$U_n$ has harmonic mass at most $H_n^r=o(T_n)$ for its fixed length $r$.
For the remaining components, if at least one nontrivial component meets
$[1,U_n]$, choose the one of maximal capped oscillation and use
\eqref{eq:cycle-envelope-maximum}; the summation in (i), together with
\eqref{eq:lower-boundary-cycle-sum}, is then $O_L(T_n^{m-1})$.  If no such
component exists, every remaining component is either a fixed point or wholly
above $U_n$, and its harmonic mass is $O(T_n)$.  Thus any collection
containing a wholly upper component contributes $o(T_n^m)$.

It remains to treat crossing components.  Let $h\ge1$ be the total number of
vertices above $U_n$.  For every component meeting $[1,U_n]$, use the capped
oscillation \eqref{eq:capped-log-oscillation}, and let $\Omega$ be their
maximum.  Corollary \ref{cor:endpoint-cycle-envelope} supplies the factor
$\Psi_L(\Omega)$.  A crossing component has its lower anchor in
$[U_ne^{-\Omega},U_n]$, so it has no free $T_n$ translation factor; its upper
vertices contribute $H_n^h$.  The harmonic-volume bound therefore gives
\[
\begin{aligned}
&\sum_{\Gamma:\ \Gamma\text{ has a crossing component}}
\Pp(E_\Gamma)\\
&\qquad\le C_LH_n^hT_n^{m-1}
\sum_{k\ge0}(2+k)^{L-m+1}\Psi_L(k)
=O_L(H_n^hT_n^{m-1})=o(T_n^m),
\end{aligned}
\tag{10.56}\label{eq:crossing-boundary-cycle-sum}
\]
because $h$ and $L$ are fixed and $(\log\log n)^h=o(\log n)$.  This completes
(iii).
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:endpoint-short-cycles}]
Let
\[
        m=\sum_{r=1}^Rm_r,
        \qquad
        L=\sum_{r=1}^Rrm_r.
\]
If $m=0$, the assertion is trivial.  Expanding the mixed factorial moment gives
a sum over ordered collections of distinct directed cycles.  Collections
sharing a vertex have probability zero, so only vertex-disjoint collections
contribute.  The falling factorial orders cycles of the same length; hence no
$m_r!$ divisor appears.

Fix $M<\infty$ and $\eta>0$.  Call a collection good if all vertices lie in
$[L_n,U_n]$, every component has logarithmic oscillation at most $M$, and all
$L$ vertices are pairwise separated by more than $\eta$ on logarithmic scale.
For a good collection, every source-to-target ratio lies in
$[e^{-M},e^M]$, and the sorted targets are separated by ratios at least
$e^\eta$.  Proposition \ref{prop:endpoint-general-entry} therefore gives,
uniformly,
\[
        \Pp(E_\Gamma)
        =(1+o(1))\prod_{a\mapsto b\in\Gamma}
        \frac1b k_\gamma\!\left(\log\frac ba\right).
\tag{10.57}\label{eq:good-cycle-entry-product}
\]
The total leading kernel mass of such collections is $O_L(T_n^m)$ by Lemma
\ref{lem:discrete-endpoint-trace} and the nonnegativity of the kernel, so the
accumulated uniform relative error in
\eqref{eq:good-cycle-entry-product} is $o(T_n^m)$.

For one directed cycle of length $r$, Lemma
\ref{lem:discrete-endpoint-trace} gives
\[
        k_\gamma^{*r}(0)T_n+o(T_n)
\]
when a starting vertex is distinguished.  Division by $r$ removes cyclic
rotations.  For an ordered collection of components, the unrestricted leading
kernel sum factors over components.  Equality restrictions and cross-component
close pairs remove $O_L(T_n^{m-1})$, while same-component $\eta$-bands remove
$O_{L,M}(\eta T_n^m)$.  This follows from the harmonic-coordinate proof of
Lemma \ref{lem:negligible-endpoint-cycle-configurations}; on the bounded
oscillation region the leading kernel is bounded, so the same volume estimates
apply verbatim.  Hence the good
contribution is
\[
        \prod_{r=1}^R
        \left(\frac{k_\gamma^{*r}(0)}rT_n\right)^{m_r}
        +o(T_n^m)+O_{L,M}(\eta T_n^m).
\tag{10.58}\label{eq:good-cycle-factorial-main}
\]
The same lemma controls all nongood collections.  Let first $n\to\infty$, then
$\eta\downarrow0$, and finally $M\to\infty$.  Since
\[
        T_n=\log(U_n/L_n)
        =\log n-3\log\log n+O(1)\sim\log n,
\]
\eqref{eq:good-cycle-factorial-main} proves the mixed factorial-moment
asymptotic.

For the $L^p$ conclusion, put
\[
        X_{n,r}=\frac{C_r}{\alpha_{\gamma,r}\log n}.
\]
The first two factorial moments give $X_{n,r}\to1$ in $L^2$, hence in
probability.  Given any fixed $p<\infty$, choose an integer $s>p$.  The
factorial-moment theorem and the identities expressing ordinary powers as
finite linear combinations of falling factorials give
\[
        \sup_n\Ee X_{n,r}^s<\infty.
\]
Thus $|X_{n,r}-1|^p$ is uniformly integrable, and convergence in probability
gives $X_{n,r}\to1$ in $L^p$.  Since $R$ is fixed, the same argument applies
to the vector in any norm on $\mathbb R^R$.
\end{proof}

\begin{remark}[Transpositions]
For $r=2$,
\[
\begin{aligned}
        k_\gamma^{*2}(0)
        &=\int_{\mathbb R}k_\gamma(x)k_\gamma(-x)\dd x\\
        &=\gamma K_\gamma^2
        \int_{\mathbb R}e^{-2K_\gamma\cosh t}\dd t
        =2\gamma K_\gamma^2\mathrm K_0(2K_\gamma),
\end{aligned}
\]
where $t=\gamma x$ and
$\mathrm K_0(z)=\int_0^\infty e^{-z\cosh t}\dd t$.  Thus
\[
        \Ee C_2\sim
        \gamma K_\gamma^2\mathrm K_0(2K_\gamma)\log n.
\]
In the Sukhatme case this coefficient is $\mathrm K_0(2)$.
\end{remark}

% END ARCHIVED BLOCK: endpoint-short-cycles

\section{Short cycles across a cutoff and in moving windows}

For Lemma~\ref{lem:forced-deletion}, the induction state consists of the
current alive set, the marked surviving label and the number of ordinary
draws still required. A forced competitor removal decreases the set; an
ordinary removal uses the survival recursion. Histories where the
prescribed forced label is already dead carry weight zero. When $q+L\ge n$
the extra survival factor is one (equivalently take zero ordinary draws).
In the point-constraint saddle, the compact neighborhood in
\eqref{eq:endpoint-point-compact-localization} gives
$|u_j|\le C\sqrt{q_j}$ after scaling. Extension by zero on its complement
therefore gives an integrable Gaussian majorant. For the discrete trace one
can use $\bar k(v)=\sup_{|w-v|\le2} k_\gamma(w)$; the explicit formula
for $k_\gamma$ gives the same exponential or superexponential character
of the two tails. A probability normalization of this majorant is
unnecessary.

Write $\omega(C)=\max_{a\in C}\log a-\min_{a\in C}\log a$.

\begin{proposition}[Logarithmic cut crossing]\label{prop:cut-crossing}
For fixed $r$ there are $c,C>0$ such that for all sufficiently large $n$,
$1\le b\le n$ and $d\ge0$, the expected number of $r$-cycles containing
a vertex at most $b$ and a vertex strictly larger than $be^d$ is at most
$C\exp[-c\exp(cd)]$.
\end{proposition}
\begin{proof}
First remove the cap from Lemma~\ref{lem:endpoint-survival-tail}.
Lemma~\ref{lem:full-array-potter} applies to every $s\le p$.
With $m=q+L$ and $d'=p/m$ large choose
$s=\lfloor m(d')^{\beta/(1+\beta)}\rfloor$, $\beta=\gamma/2$.
Then $s<p$, every label up to $s$ survives past $1/\lambda_{n,s}$
with probability at least $e^{-1}$ independently, and
$\lambda_{n,p}/\lambda_{n,s}\ge c(p/s)^\beta$.
The same Chernoff argument therefore gives
$\Pp(\tau_n(p)\le q+L)\le C\exp[-c(p/(q+L))^{\beta/(1+\beta)}]$
everywhere. Bounded $d'$ is absorbed in $C$.

For a collection of prescribed disjoint cycles with $L$ total vertices
write $D=\max_C\omega(C)$. A cycle attaining $D>0$ has a descending
edge $p\mapsto q$ with $p/q\ge e^{D/L}$, by multiplying ratios along
the directed path from its largest to its smallest vertex. Since
$q+L\le(1+L)q$, Lemma~\ref{lem:forced-deletion}, the preceding survival
estimate and telescoping of the cycle rate ratios give
\[
 \Pp(E_\Gamma)\le\frac{C_L}{\prod_{a\in V(\Gamma)}a}
                     \exp[-c_L e^{c_LD}].
\]
Increasing $C_L$ covers $D=0$. For a single cycle crossing the cut with
$k\le D<k+1$, $k\ge\lfloor d\rfloor$, its smallest log coordinate belongs
to $[\log b-k-1,\log b]$. Every other log coordinate is within $k+1$ of
the smallest. The harmonic mass of any log interval of length $u$ in
$[0,\log n]$ is at most $2+u$. Thus the contribution for this $k$ is
at most $C_r(k+3)^r\exp[-c_r e^{c_rk}]$. Summing $k\ge\lfloor d\rfloor$
proves the claim after changing constants.
\end{proof}

\begin{theorem}[Cycle counts in a moving logarithmic window]\label{thm:log-window-cycles}
Let $1\le l_n<u_n\le n$ and $t_n=\log(u_n/l_n)\to\infty$.
Let $C_{n,r}[l_n,u_n]$ count $r$-cycles all of whose vertices lie in
$[l_n,u_n]$. For every fixed choice of nonnegative integers $m_1,\ldots,m_R$,
\[
 \Ee\prod_{r\le R}(C_{n,r}[l_n,u_n])_{m_r}
 \sim \prod_{r\le R}(\alpha_{\gamma,r}t_n)^{m_r}.
\]
The vector $C_{n,r}[l_n,u_n]/t_n$ converges to
$(\alpha_{\gamma,r})_{r\le R}$ in every fixed $L^p$, $1\le p<\infty$.
\end{theorem}
\begin{proof}
Put $m=\sum m_r$, $L=\sum rm_r$, and assume $m\ge1$.
For a collection with maximal oscillation in $[k,k+1)$ choose its minimal
vertex as an anchor in each component. Each anchor has harmonic mass
$O(t_n+1)$, and the remaining vertices each have mass $O(k+2)$ once
their anchor is fixed. The unrestricted envelope in the preceding proof
therefore bounds the contribution with oscillation above $M$ by
\[
 O_L((1+t_n)^m)\sum_{k\ge\lfloor M\rfloor}(k+2)^{L-m}
                  C_L\exp[-c_L e^{c_L k}].
\]
Trim log intervals of width $\sqrt{t_n}$ from both ends. A collection
meeting the trimmed part has one anchor within $k+1$ of that part,
so that anchor now has mass $O(1+\sqrt{t_n}+k)$. Summing over $k$ shows
that the removed mass is $O_L((1+\sqrt{t_n})(1+t_n)^{m-1})=o(t_n^m)$.
The inner window has lower endpoint diverging, upper endpoint $o(n)$,
and logarithmic length $t_n-2\sqrt{t_n}\sim t_n$.

On this window, restrict first to oscillations at most $M$. A
same-component pair within log-distance $\eta$ restricts one relative
coordinate to harmonic mass $O(\eta+1/(l_ne^{\sqrt{t_n}}))$; a
cross-component pair within that distance restricts one anchor to a log
interval of length $O_M(1)$. The corresponding normalized errors are
$O_{L,M}(\eta+o(1))$ and $O_{L,M}(1/t_n)$.
On the remaining configurations Proposition~\ref{prop:endpoint-general-entry}
and Lemma~\ref{lem:discrete-endpoint-trace} now apply exactly as in the
proof of Theorem~\ref{thm:endpoint-short-cycles}, with the trimmed window
as integration domain. For the kernel weights the omitted oscillation
tail likewise vanishes, by \eqref{eq:trace-discrete-tail} and factorization
over components. Divide by $r$ for each cycle of length $r$ and take
$n\to\infty$, $\eta\downarrow0$, then $M\to\infty$. The second and
higher moment argument in that theorem gives the joint $L^p$ assertion.
\end{proof}


\begin{thebibliography}{99}


\bibitem{EndpointLong}
C. D. Long. \emph{Endpoint-Regular Fixed-Point Universality}.
\newblock \href{https://github.com/long-mathematics/luce-tsetlin-permutations/blob/698ec947be17f38aacd2ee2e4ec3e62fd9948c08/papers/endpoint-regular-universality/endpoint-regular-universality.tex}{Versioned manuscript, sections 4 and 5}.

\bibitem{SellkeWang2026}
M. Sellke and J. Wang.
\newblock Fixed Points and Short Cycles of Luce Permutations:
Poisson Limits and Power-Law Endpoint Singularities.
\newblock Public manuscript, repository version 4 October 2026,
commit \texttt{385ad1efa1f4}, inspected 1 December 2026.
\newblock \href{https://github.com/jamiewang713/Lean_Luce/blob/385ad1efa1f49293f2689ecb22fb33e3e749ca47/fixed_points_sampled_profile.tex}{Versioned source}.

\bibitem{CDK2024}
S. Chatterjee, P. Diaconis, and G. B. Kim.
\newblock Enumerative theory for the Tsetlin library.
\newblock \emph{Journal of Algebra} 655 (2024), 139--162.
\newblock \href{https://doi.org/10.1016/j.jalgebra.2023.08.009}{Publisher edition}.

\bibitem{BCD2026}
J. Borga, S. Chatterjee, and P. Diaconis.
\newblock Permuton and local limits for the Luce model.
\newblock arXiv:2509.07729v3, revised 29 September 2026. Accepted for publication in the \emph{Annals of Applied Probability}.
\newblock \url{https://arxiv.org/abs/2509.07729v3}.


\bibitem{BGT1987}
N. H. Bingham, C. M. Goldie, and J. L. Teugels.
\newblock \emph{Regular Variation}.
\newblock Encyclopedia of Mathematics and its Applications, vol. 27.
\newblock Cambridge University Press, Cambridge, 1987.
\newblock \href{https://doi.org/10.1017/CBO9780511721434}{Publisher edition}.

\end{thebibliography}
\end{document}